\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[hmargin=27mm,vmargin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Pell-Number Filtrations of Quandle Orbit Series and Unbounded Reductivity Indices},pdfauthor={Danil Pokulevskii},pdfsubject={Finite quandles and orbit series},pdfkeywords={quandles, orbit series, Pell numbers, reductivity, retractions, Engel elements}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F}
\newcommand{\Inn}{\operatorname{Inn}}
\newcommand{\Orb}{\operatorname{Orb}}
\newcommand{\R}{\mathcal R}
\newcommand{\LR}{\mathcal{LR}}
\newcommand{\OS}{\mathcal{OS}}
\newcommand{\tOS}{t\mathcal{OS}}
\newcommand{\op}{\triangleright}
\title{Pell-Number Filtrations of Quandle Orbit Series and Unbounded Reductivity Indices}
\author{Danil Pokulevskii\\[3pt]\small Novosibirsk State Technical University, Novosibirsk, Russia\\\small ORCID: \href{https://orcid.org/0009-0005-9873-1294}{0009-0005-9873-1294}}
\date{December 13, 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $k,j,i$ be the least positive local reductivity index, singleton orbit-series depth and reductivity index of a finite reductive quandle. We compute the principal orbit series for two families of conjugacy classes of involutions with $k=2$ and unbounded $j$. For a full $3\times3$ matrix enlargement of the Noce--Tracey--Traustason construction over a square-free polynomial algebra on $n\geq2$ variables, the depth is $\min\{r\geq1:2P_r>n\}$, where $P_r$ is the $r$th Pell number. Four independent parameters determine every term, its size and the branching of the orbit tree. The calculation extends to finite commutative $\F_2$-algebras with residue field $\F_2$ in which each element of the augmentation ideal squares to zero. We determine the minimum order at prescribed minimum depth within this full matrix model and characterize equality. The original finite-label groups instead give depth $\lfloor\log_3 n\rfloor+1$ for $n\geq3$. In the other direction, the Cohen construction already yields finite involutory examples with $(k,j,i)=(2,2,m)$ for every $m\geq2$. We describe two explicit quotients and compute all iterated retraction sizes for the unitriangular family. These calculations give negative answers to both parts of Question~5.25 of Bonatto, Crans, Nasybullov and Whitney. We also bound the subnormal defect of a cyclic subgroup generated by a left $s$-Engel element in a soluble group of derived length $d\geq1$ by $1+(s-1)(d-1)$.
\end{abstract}

\section{Introduction and main results}
Bonatto, Crans, Nasybullov and Whitney \cite{BCNW} compared several finiteness conditions on quandles. By \cite[Proposition~5.13 and Corollary~5.19]{BCNW}, for finite locally reductive quandles the relevant indices exist and satisfy $k\leq j\leq i$; their Question~5.25 (numbering of arXiv version~3) asks whether $j$ can be bounded in terms of $k$, and whether $i$ can be bounded in terms of $j$. We give elementary constructions disproving both bounds. The connection between local reductivity of conjugation-stable subsets and Engel identities is already established in \cite[Proposition~3.7]{BCNW}; our direct matrix calculation specializes it to pairs of involutions. Example~5.15 of \cite{BCNW} already exhibits $k=2$, $j=3$, $i=5$ on sixteen elements, but does not establish unboundedness. Their Corollary~5.24 bounds $i$ by three when the \emph{whole} conjugation quandle of a group belongs to $\tOS_2$. Our second construction instead uses a proper union of conjugacy classes, so it does not contradict that corollary.

The first construction is a full-matrix enlargement of the group-theoretic example of Noce, Tracey and Traustason \cite{NTT}, whose Lie-algebra input goes back to Traustason \cite{Traustason93}; see also Hadjievangelou and Traustason \cite{HT}. We give the precise inclusion in Section~\ref{sec:NTTcomparison}. Instead of invoking a presentation or an Engel-element theorem, we work directly with rank-one perturbations of the identity over a finite commutative algebra. The useful extra feature of this model is an exact description of the descending principal orbit terms by four independent parameters in powers of the augmentation ideal. The recurrence for the ideal powers is governed by Pell numbers. We also extend the calculation to arbitrary finite commutative coefficient algebras with augmentation ideal consisting of square-zero elements and determine the least possible order subject to a prescribed lower bound on depth within this full matrix model, including the equality case. The resulting orbit trees can be described explicitly.

For the second question the older group constructions suffice even with involutivity and a prescribed number of orbits. We give the short deduction from the Cohen algebra over $\F_2$ in Section~\ref{sec:cohen}, following Grbi\'c and Wu \cite{GW}. The wreath-product and unitriangular examples of Section~\ref{sec:wreath} are explicit quotients of this construction. The sizes of their marked conjugacy classes, and in particular the sizes of all iterated retractions in the unitriangular case, need separate calculations. The binary unitriangular family is also the one used by Donahue \cite{Donahue}. Our focus is on the filtrations and exact counts, not on priority for the qualitative counterexamples.

\section{Definitions and conjugation orbits}
We use left quandles: $x\op x=x$, the left translations $L_x(y)=x\op y$ are bijective, and $L_x(y\op z)=L_x(y)\op L_x(z)$. The group $\Inn(Q)$ generated by all $L_x$ acts by automorphisms. A conjugation-stable subset of a group is a quandle under $x\op y=xyx^{-1}$.

For $s\geq1$, a quandle is $s$-reductive when the left-associated expression $((x\op y_1)\op y_2)\cdots\op y_s$ is independent of $x$ for every $y_1,\ldots,y_s$; it is $s$-locally reductive when the same expression with all $y_l=y$ equals $y$. Denote these classes by $\R_s$ and $\LR_s$. An orbit series starts at $S_0=Q$ and chooses $S_{r+1}$ to be an inner orbit in $S_r$. For a fixed $x$, the principal orbit series at $x$ chooses the orbit of $x$ at every step. Write $\tOS_s$ for the class in which every orbit series reaches a singleton by step $s$, and $\OS$ for the class in which every orbit series stabilizes in finite time. As in \cite{BCNW}, define
\begin{align*}
 k(Q)&=\min\{s\geq1:Q\in\LR_s\},\\
 j(Q)&=\min\{s\geq1:Q\in\tOS_s\},\\
 i(Q)&=\min\{s\geq1:Q\in\R_s\}
\end{align*}
when the respective sets are nonempty. We use the convention that the trivial group has nilpotency class zero. The following criterion is classical \cite[Proposition~3.2]{BCNW}; we include a proof to make the reductivity calculations independent of external theorems. Darn\'e \cite[Corollary~2.10]{Darne} calls the same class $s$-nilpotent.
\begin{lemma}[Reductivity criterion]\label{lem:red}
For every quandle $Q$ and $s\geq1$,
\[
 Q\in\R_s\quad\Longleftrightarrow\quad
 \Inn(Q)\text{ is nilpotent of class at most }s-1.
\]
\end{lemma}
\begin{proof}
Put $G=\Inn(Q)$ and $T=\{L_x:x\in Q\}$. By equivariance, $L_{x\op y}=L_xL_yL_x^{-1}$, so $T$ is a conjugation-stable generating subset of $G$ and the map $x\mapsto L_x$ is a surjective quandle homomorphism to $T$. The action of $G$ by conjugation on $T$ has image $\Inn(T)$ and kernel $C_G(T)=Z(G)$. Hence $\Inn(T)\cong G/Z(G)$.

For $s=1$, independence of $x$ means that all $L_x$ are equal, and idempotence forces their common value to be the identity. Thus the criterion holds. For $s\geq2$, independence of $x$ in the expression defining $s$-reductivity, for every final argument $y_s$, is equivalent to independence of $x$ of the translation associated with the preceding expression of length $s-1$. Since the translation map is a surjective homomorphism, this is precisely $(s-1)$-reductivity of $T$. By induction it is equivalent to $G/Z(G)$ having nilpotency class at most $s-2$. In turn this means $\gamma_{s-1}(G)\leq Z(G)$, equivalently $\gamma_s(G)=1$. This proves the criterion.
\end{proof}

\begin{lemma}\label{lem:orbits}
Let $S$ be a subquandle of a conjugation quandle in a group $G$. Then $\Orb(x,S)=\{hxh^{-1}:h\in\langle S\rangle\}$ for $x\in S$. If $Q$ is a single $G$-conjugacy class, all orbit series in $Q$ have the same term cardinalities as the principal series at any fixed $a\in Q$.
\end{lemma}
\begin{proof}
The translations of $S$ are the restrictions of conjugation by its elements, proving the first assertion. For any finite prefix $S_0,\ldots,S_r$ of an orbit series, choose $x\in S_r$. At every earlier step $x$ belongs to the chosen orbit, so this prefix agrees with the principal series at $x$. Conjugation by an element of $G$ sending $x$ to $a$ preserves $Q$ and carries principal series to principal series. Thus each finite prefix has the claimed cardinalities. This argument does not require the entire infinite series to have a common point.
\end{proof}
For a conjugation-stable generating subset $Q$ of $G$, the action of $G$ by conjugation on $Q$ has image $\Inn(Q)$ and kernel $C_G(Q)=Z(G)$. In particular, $\Inn(Q)\cong G/Z(G)$.

\begin{lemma}[Subnormal defect]\label{lem:defect}
Suppose $Q=a^G$ is a nonsingleton conjugacy class of an involution, and let $K_0=\langle Q\rangle$, $K_{r+1}=\langle a^{K_r}\rangle$. Then the first singleton index of $Q$ equals the subnormal defect of $\langle a\rangle$ in $K_0$, allowing infinity when there is no finite subnormal chain.
\end{lemma}
\begin{proof}
For the principal terms $S_r$ at $a$, Lemma~\ref{lem:orbits} gives $K_r=\langle S_r\rangle$ by induction. Since all elements of $S_r$ have order two, $S_r=\{a\}$ if and only if $K_r=\langle a\rangle$. The sequence $(K_r)$ is the lower normal closure tower of $\langle a\rangle$ in $K_0$, each step normal in the preceding one. Any subnormal chain from $\langle a\rangle$ to $K_0$ of length $d$ contains the successive terms of this tower in reverse order, by induction using normality and containment of $\langle a\rangle$. Thus the first index at which the tower reaches $\langle a\rangle$ equals the least such $d$. Homogeneity gives the same singleton index for all orbit series.
\end{proof}
The connection with normal closure towers is also discussed in \cite{Pokulevskii}. In the finite case the defect is finite precisely when $K_0$ is a $2$-group: a subnormal $2$-subgroup of a finite group lies in its largest normal $2$-subgroup (induct along the subnormal chain using characteristicity of $O_2$), and $K_0$ is generated by conjugates of $\langle a\rangle$ in $G$. Indeed $K_0$ is normal in $G$ and $O_2(K_0)$ is characteristic in $K_0$, hence normal in $G$. Conversely, every subgroup of a finite $2$-group is subnormal. This observation concerns the \emph{defect}, not merely the nilpotency class of the normal closure.

\subsection{Derived length and orbit-series depth}

Gruenberg \cite[Lemma~12, p.~162]{Gruenberg} obtained the defect bound $sd$ for a left $s$-Engel element of a soluble group of derived length $d$. We refine this estimate by keeping track of the generators that enter each abelian factor. Write $K^{(0)}=K$ and $K^{(h+1)}=[K^{(h)},K^{(h)}]$. We use $[g,{}_1a]=[g,a]=gag^{-1}a^{-1}$ and $[g,{}_{s+1}a]=[[g,{}_sa],a]$. The Engel hypothesis is unchanged if one uses $g^{-1}a^{-1}ga$ instead: for $f(g)=[g,a]$ and $h(g)=g^{-1}a^{-1}ga$, one has $h^s(g^{-1})=a^{-s}f^s(g)^{-1}a^s$ by induction, with superscripts on maps denoting iteration.

\begin{proposition}\label{prop:derived}
Let $K$ be soluble of finite derived length $d\geq1$. If $a\in K$ and $[g,{}_sa]=1$ for every $g\in K$ for some fixed $s\geq1$, then
\[
 \operatorname{def}_K(\langle a\rangle)\leq 1+(s-1)(d-1).
\]
Here defect is the least length of a subnormal chain.
\end{proposition}
\begin{proof}
If $d=1$ the group is abelian, and if $s=1$ the element is central. In either case the defect is at most one. Assume $d,s\geq2$ and put
\[
 D_0=K,\qquad D_{m+1}=\langle [u,a]:u\in D_m\rangle.
\]
Inductively $a$ normalizes $D_m$ and $D_{m+1}\leq D_m$. The lower normal closure tower of $\langle a\rangle$ has terms $T_m=D_m\langle a\rangle$: conjugating $a$ by $u a^k\in T_m$ gives $[u,a]a$, and the normal closure also contains $a$ itself.

We claim that for $m\geq1$ and $1\leq h<d$,
\[
 D_m\leq K^{(h)}\quad\Longrightarrow\quad D_{m+s-1}\leq K^{(h+1)}.
\]
On $K^{(h)}/K^{(h+1)}$ the map $g\mapsto[g,a]$ induces the additive endomorphism $\Delta=1-\alpha$, where $\alpha$ is conjugation by $a$. Denote images in this factor by bars. Since $D_{m+t}\leq K^{(h)}$ for $t\geq0$, we have $\overline{D_{m+t}}=\Delta^t(\overline{D_m})$ by induction. Now $\overline{D_m}$ is generated by the images of individual commutators $[u,a]$ with $u\in D_{m-1}$. The element $u$ need not lie in $K^{(h)}$, but $[u,a]$ does, and
\[
 \Delta^{s-1}\bigl(\overline{[u,a]}\bigr)
   =\overline{[u,{}_s a]}=0.
\]
Additivity gives the claim on the whole image. Starting at $D_1\leq K'$ and applying the claim $d-1$ times gives $D_{1+(s-1)(d-1)}\leq K^{(d)}=1$, as required.
\end{proof}
This estimate need not be sharp. For $s=2$, every $[g,a]$ commutes with $a$. Thus $a$ commutes with each of its conjugates, which therefore commute pairwise. The normal closure is abelian and the defect is at most two, regardless of $d$.

\begin{corollary}\label{cor:derived}
Let $Q=a^G$ be a conjugacy quandle of involutions in $\LR_2$ with nontrivial operation, consisting of a single $G$-conjugacy class, and suppose $K=\langle Q\rangle$ has finite derived length $d$. Then $d\geq2$ and $j(Q)\leq 2d-1$.
\end{corollary}
\begin{proof}
For involutions $x,y\in Q$, local $2$-reductivity gives $(xy)^4=1$ by expanding $(x\op y)\op y=y$. For every $g\in G$, put $c=[g,a]$. It is a product of two elements of $Q$, so $c^4=1$, and conjugation by $a$ inverts $c$. Hence $[g,{}_3 a]=[c,{}_2 a]=c^4=1$. If $K$ were abelian, $Q$ would be a trivial quandle. Hence $d\geq2$, and Proposition~\ref{prop:derived} and Lemma~\ref{lem:defect} apply.
\end{proof}
The same quandle bound $j(Q)\leq 2d-1$ also follows from the extension method of \cite[Proposition~5.21]{BCNW}. The proposition itself gives the product of the quandle solvability length and local reductivity index; here one can count the first group layer separately. To see this directly, project $Q\subseteq K$ first to $K/K'$, where the image is trivial, then use the successive quotients by the derived terms of $K$. At each subsequent step the projection has fibres contained in cosets of an abelian normal subgroup $A$. In additive coordinates $x a_0$ with $x\in A$ and fixed coset representative $a_0$, the operation on the coset is $(1-\alpha)x+\alpha y$, where $\alpha$ is conjugation by $a_0$ on $A$. Such a quandle is medial, as are its subquandles. Each fibre inherits local $2$-reductivity from the corresponding image of $Q$ and hence has singleton depth at most two by \cite[Corollary~5.20]{BCNW}. Surjections map principal orbit terms onto their images, so after the first singleton image the remaining series lies in a fibre; iterating over the $d-1$ remaining derived layers gives $1+2(d-1)$. This last argument is an application of the known extension principle, not a new general solvability theorem. Proposition~\ref{prop:derived} concerns arbitrary left Engel elements, rather than only this quandle setting. No fixed finite derived length suffices for the first family as its singleton depth tends to infinity.

\section{A matrix family with exact Pell-number depth}\label{sec:pell}
Fix $n\geq1$, and let
\[
 R=\F_2[t_1,\ldots,t_n]/(t_1^2,\ldots,t_n^2),\qquad
 J=(t_1,\ldots,t_n).
\]
We refer to this truncated polynomial algebra with square-zero generators as the square-free polynomial algebra, since its basis consists of square-free monomials. For $A\subseteq\{1,\ldots,n\}$ put $t_A=\prod_{l\in A}t_l$. The $t_A$ form a basis, and $J^h$ is spanned by the $t_A$ with $|A|\geq h$. Every element of $J$ squares to zero, $J^{n+1}=0$, and each member of $1+J$ is its own inverse. Put $a=I+E_{12}$, and define
\[
 G=\langle a,\, I+M_3(J)\rangle\leq\operatorname{GL}_3(R),
 \qquad Q_n=a^G.
\]
Here $a^H=\{hah^{-1}:h\in H\}$ for a subgroup $H$ and $E_{ij}$ denotes a matrix unit. The subgroup $I+M_3(J)$ is the kernel of reduction modulo $J$ on $\operatorname{GL}_3(R)$. It is a finite $2$-group: the filtration $I+M_3(J^h)$ has elementary abelian factors. The image of $G$ modulo $J$ has order two, so $G$ is a finite $2$-group. Its conjugacy class $Q_n$ consists of involutions, hence is an involutory quandle.

Define $H_0=G$, $H_{r+1}=\langle a^{H_r}\rangle$ and $S_r=a^{H_r}$. Each $H_{r+1}$ is normal in $H_r$. By Lemma~\ref{lem:orbits}, $S_0,S_1,\ldots$ is the principal orbit series at $a$.

Let $P_0=0,P_1=1$ and $P_{r+2}=2P_{r+1}+P_r$ be the Pell numbers. Set
\[
 b_r=P_{r+1},\qquad c_r=P_{r+1}+P_r,\qquad
 d_0=1,\quad d_r=2P_r\quad(r\geq1).
\]
Equivalently $b_0=c_0=1$ and
$b_{r+1}=b_r+c_r$, $c_{r+1}=2b_r+c_r$.
For positive integers $h$ write
\[
 N_n(h)=\sum_{l=h}^n\binom nl
\]
with value zero when $h>n$.

\begin{theorem}\label{thm:pell}
The principal term $S_r$ is exactly the set of matrices $I+uv^{\mathsf T}$ with
\[
 \begin{split}
 u&=(1,p,q)^{\mathsf T},\qquad
 v=(pD+qs,D,s)^{\mathsf T},\\
 p&\in J^{c_r},\qquad q,s\in J^{b_r},\qquad D\in1+J^{d_r}.
 \end{split}
\]
The four parameters are unique. Consequently
\[
 |S_r|=2^{\,N_n(c_r)+2N_n(b_r)+N_n(d_r)},\qquad
 |Q_n|=2^{4(2^n-1)}.
\]
For $n\geq2$, $k(Q_n)=2$, and
\[
 j(Q_n)=\min\{r\geq1:2P_r>n\}.
\]
\end{theorem}

\subsection{Local reductivity}
Write $a=I+N$ and an arbitrary conjugate $b=I+M$, with $N=e_1e_2^{\mathsf T}$ and $M=u'v'^{\mathsf T}$, where $u'=he_1$, $v'^{\mathsf T}=e_2^{\mathsf T}h^{-1}$ for $h\in G$. We have $N^2=M^2=0$. Since $h$ reduces to $I$ or $a$ modulo $J$, $u'$ and $v'$ reduce to $e_1$ and $e_2$ respectively. Thus $\alpha=e_2^{\mathsf T}u'$ and $\beta=v'^{\mathsf T}e_1$ lie in $J$ and satisfy $\alpha^2=\beta^2=0$.

For $B=ab$ one has $B^{-1}=ba$ and, in characteristic two, $B+B^{-1}=NM+MN$. Now
$(NM)^2=\alpha\beta NM=0$, since $NM$ already contains the scalar $\alpha$; similarly $(MN)^2=0$. The mixed products vanish by $N^2=M^2=0$. Hence $(B+B^{-1})^2=0$, which implies $B^2=B^{-2}$ and $B^4=I$. Simultaneous conjugation gives $(xy)^4=I$ for every $x,y\in Q_n$. As $x,y$ are involutions,
\[
 (x\op y)\op y=xyxyxyx=(xy)^4y=y.
\]
This establishes $Q_n\in\LR_2$.

\subsection{Upper bounds on the orbit parameters}
We prove the following entry restrictions for $r\geq1$ and $h\in H_r$:
\begin{equation}\label{eq:entries}
 \begin{gathered}
 \det h=1,\quad h\bmod J\in\{I,a\bmod J\},\\
 h_{21}\in J^{c_r},\quad h_{23},h_{31}\in J^{b_r},\\
 h_{13},h_{32}\in J^{b_{r-1}},\quad h_{33}-1\in J^{d_r}.
 \end{gathered}
\end{equation}
At $r=0$ all diagonal entries are in $1+J$ and all off-diagonal entries except possibly $h_{12}$ lie in $J$. In all steps the diagonal entries are units. Write $\eta=\det h$ and let $w^{\mathsf T}=e_2^{\mathsf T}h^{-1}$. Cofactors give
\[
 \begin{aligned}
 \eta w_1&=h_{21}h_{33}+h_{23}h_{31},\\
 \eta w_2&=h_{11}h_{33}+h_{13}h_{31},\\
 \eta w_3&=h_{11}h_{23}+h_{13}h_{21}.
 \end{aligned}
\]
The conjugate $h a h^{-1}$ is $I+(he_1)w^{\mathsf T}$. Supposing the bounds $h_{21}\in J^{c_r}$ and $h_{23},h_{31}\in J^{b_r}$ hold (also at $r=0$), its entries at $(2,1),(3,1),(2,3)$ are, respectively,
\[
 \eta^{-1}h_{21}h_{23}h_{31},\qquad
 \eta^{-1}h_{31}h_{21}h_{33},\qquad
 \eta^{-1}h_{21}h_{11}h_{23}.
\]
The simplifications use $h_{21}^2=h_{31}^2=0$. Their ideal powers are at least $c_r+2b_r=c_{r+1}$, $b_r+c_r=b_{r+1}$ and $b_{r+1}$. The $(1,3)$ and $(3,2)$ entries lie in $J^{b_r}$, and the $(3,3)$ entry minus one lies in $J^{2b_r}$, directly from the cofactor formulas and $c_r\geq b_r$. The conjugate has determinant one and reduces to $a$.

For completeness these restrictions persist on the subgroup generated by the conjugates. Put $b'=b_{r+1}$, $c'=c_{r+1}$, $b=b_r$. Under matrix multiplication, terms involving diagonal entries preserve the stated ideals. In the $(2,1)$ entry the other product has degree at least $2b'\geq c'$. For the $(2,3)$ and $(3,1)$ entries the other products have degree at least $c'+b\geq b'$. For $(1,3)$ and $(3,2)$ they have degree at least $b'\geq b$. The off-diagonal products in $(3,3)$ have degree at least $b'+b\geq2b$. The diagonal product there is still congruent to one modulo $J^{2b}$. The determinant and reduction restrictions are multiplicatively closed. Since the generators are involutions, closure under products suffices. This proves \eqref{eq:entries} by induction.

For $h\in H_r$, normalize $he_1$ by its unit first coordinate $h_{11}$, and multiply $w^{\mathsf T}$ by $h_{11}$. This gives $u=(1,p,q)^{\mathsf T}$ with $p=h_{21}/h_{11}$, $q=h_{31}/h_{11}$, and $v_2=D$, $v_3=s$. The displayed cofactor formulas give $s\in J^{b_r}$, and when $r\geq1$,
\[
 D=h_{11}w_2=h_{33}+h_{11}h_{13}h_{31}
\]
because $\det h=1$ and $h_{11}^2=1$. The last product belongs to $J^{b_{r-1}+b_r}\subseteq J^{d_r}$. Hence $D\in1+J^{d_r}$. For $r=0$ this follows from reduction modulo $J$. Finally $v^{\mathsf T}u=0$, so $v_1=pD+qs$. This proves all required upper restrictions.

\subsection{Realizing every allowed parameter}
Write $x_{ij}(A)=I+t_A E_{ij}$ for $A\ne\varnothing$. We claim that $H_r$ contains all such elementary matrices of the following types:
\[
 x_{21}(A)\ (|A|\geq c_r),\qquad
 x_{23}(A),\,x_{31}(A)\ (|A|\geq b_r),
\]
and, for $r\geq1$, the diagonal matrices
$\operatorname{diag}(1,1+t_A,1+t_A)$ with $|A|\geq d_r$.
The elementary matrices are in $H_0$ by definition; the required diagonal matrices for $r=0$ also belong to $I+M_3(J)$.

Use the commutator convention $[g,h]=ghg^{-1}h^{-1}$. Since $a\in H_{r+1}\trianglelefteq H_r$, the commutators
\[
 [x_{23}(B),a]=x_{13}(B),\qquad
 [x_{31}(B),a]=x_{32}(B)
\]
belong to $H_{r+1}$ for $|B|\geq b_r$. For disjoint $A,B$ of sizes at least $c_r,b_r$, the commutators
\[
 [x_{21}(A),x_{13}(B)]=x_{23}(A\cup B),\qquad
 [x_{32}(B),x_{21}(A)]=x_{31}(A\cup B)
\]
also belong to $H_{r+1}$. Every set of size at least $c_r+b_r$ admits such a partition. Bracketing $x_{23}(A\cup B)$ with $x_{31}(C)\in H_r$ for a disjoint $C$ of size at least $b_r$ gives $x_{21}(A\cup B\cup C)$, proving the next $21$ bound. All these identities follow by multiplying matrix units; disjointness yields the monomial of the union, and characteristic two removes minus signs. Normality of $H_{r+1}$ in $H_r$ justifies the membership at each step.

For disjoint $A,B$ with $|A|,|B|\geq b_r$ one further has
\[
 [x_{23}(A),[x_{31}(B),a]]
   =\operatorname{diag}(1,1+t_At_B,1+t_At_B).
\]
Indeed the inner commutator is $I+t_BE_{32}$, and the commutator of $I+t_AE_{23}$ and $I+t_BE_{32}$ equals the diagonal matrix displayed, since $t_A^2=t_B^2=0$. This gives the diagonal generators for all monomials of degree at least $2b_r=d_{r+1}$. This completes the induction.

Products of elementary matrices with the same matrix unit realize arbitrary coefficients in the corresponding ideals. Products of $1+t_A$ with $|A|\geq d$ generate $1+J^d$: successively cancel nonzero coefficients in increasing degree by multiplying by the appropriate factor; extra terms have higher degree, so the procedure terminates. Thus for arbitrary permitted $p,q,s,D$ the matrix
\[
 h=(I+qE_{31})(I+pE_{21})
      \operatorname{diag}(1,D,D)(I+D^{-1}sE_{23})
   =\begin{pmatrix}1&0&0\\p&D&s\\q&0&D\end{pmatrix}
\]
belongs to $H_r$, including $r=0$. Since $D^2=1$, the first column of $h$ is $u$ and the second row of $h^{-1}$ is $(pD+qs,D,s)$. Consequently $hah^{-1}=I+uv^{\mathsf T}$, which proves attainability.

\subsection{Cardinalities and exact depth}
The first row of $uv^{\mathsf T}$ determines $v$, and its second column is $Du$, determining $u$ since $D$ is a unit. Thus the parameters are unique. The dimension of $J^h$ over $\F_2$ is $N_n(h)$, proving the cardinality formula in Theorem~\ref{thm:pell}. For $r\geq1$, $d_r=2P_r\leq b_r\leq c_r$. Hence $S_r=\{a\}$ exactly when $d_r>n$. Lemma~\ref{lem:orbits} then proves the stated formula for $j(Q_n)$.

For clarity, the first few depth thresholds for $n\geq1$ are
\[
\begin{array}{c|rrrrrrrr}
 j(Q_n) & 1&2&3&4&5&6&7&8\\ \hline
 \min n &1&2&4&10&24&58&140&338\\
 \max n &1&3&9&23&57&139&337&815
\end{array}
\]
Indeed, for $r\geq2$ the depth is $r$ precisely when $2P_{r-1}\leq n<2P_r$.

For $n\geq2$ we have $j(Q_n)\geq2$, so the quandle is not trivial; a nonempty trivial quandle has singleton orbits at the first step. Together with local $2$-reductivity this proves $k(Q_n)=2$. For $n=1$ the same formulas give $|Q_1|=16$ and $j(Q_1)=k(Q_1)=1$.

For example, the formulas give $16,1$ as the successive term sizes for $n=1$, and $4096,8,1$ for $n=2$. In general the recurrence for the Pell numbers gives $P_r=((1+\sqrt2)^r-(1-\sqrt2)^r)/(2\sqrt2)$, so
\[
 j(Q_n)=\frac{\log n}{\log(1+\sqrt2)}+O(1).
\]
Since $\log_2 |Q_n|=4(2^n-1)$, the depth as a function of the quandle size grows on a triple-logarithmic scale in this family. No optimality among all finite locally $2$-reductive quandles is asserted.

In the terminology of Li, Nasybullov and Yan \cite{LNY}, the orbit-series tree of $Q_n$ is level-regular. More explicitly, put $e_r=N_n(c_r)+2N_n(b_r)+N_n(d_r)$ and $j=j(Q_n)$. Every vertex at level $r<j$ has $2^{e_r-e_{r+1}}$ children. This follows because every principal series has the same cardinalities, and the children of a vertex partition its quandle into equal-sized orbits. For $r<j$ these sizes strictly decrease. Thus our formulas determine the whole rooted tree, not only its height. The general level-regularity result for a single orbit is already \cite[Lemmas~5--6]{LNY}; the contribution here is the explicit branching sequence of this family.

Each $Q_n$ is reductive because its inner group is an image of the finite $2$-group $H_1$. Thus the first part of Question~5.25 has a negative answer even among finite involutory reductive quandles.

\begin{corollary}\label{cor:infinite}
There is a locally finite involutory quandle in $\LR_2\setminus\OS$.
\end{corollary}
\begin{proof}
Embed the coefficient algebra for $n$ variables into that for $n+1$ variables, keeping $a$ fixed. The resulting group and quandle embeddings are compatible, and $Q=\bigcup_{n\geq2}Q_n$ is locally finite (every finitely generated subquandle lies in one finite member), involutory and locally $2$-reductive. Its principal terms at $a$ contain the corresponding terms in every $Q_n$ by monotonicity of orbit formation. For each fixed $r$, choose $n$ with $2P_r\leq n$ (or any $n\geq2$ for $r=0$); thus its $r$th term is not a singleton. On the other hand, orbit formation commutes with this increasing union, since a translation word uses only finitely many elements. Inductively the $r$th term is $\bigcup_n S_r(Q_n)$. An element $y$ in this term which differs from $a$ belongs to some finite matrix algebra. If $y$ belonged to every term, its unique normalized parameters from Theorem~\ref{thm:pell} would belong to arbitrarily high ideal powers in the infinite square-free polynomial algebra, forcing $p=q=s=0$ and $D=1$. Indeed each coefficient has finite degree and the intersection of those ideal powers is zero. Therefore the intersection of the principal terms is $\{a\}$, but no finite term is a singleton. The series cannot stabilize.
\end{proof}

In contrast, the connected example of \cite[Example~5.17]{BCNW} fails to reach a singleton but its orbit series is stationary. Here the series does not stabilize even though its intersection is a singleton.

\section{Exact size bounds within the matrix model}
Let $R$ now be any finite commutative unital $\F_2$-algebra with an ideal $J$ such that $R/J\cong\F_2$ and $z^2=0$ for every $z\in J$. This elementwise condition need not imply $J^2=0$: for example $t_1t_2\ne0$ in the two-variable algebra of Section~\ref{sec:pell}. The ideal is nilpotent: a basis of $J$ over $\F_2$ is finite, and every sufficiently long product of basis elements repeats a factor. Define $G_R=\langle a,I+M_3(J)\rangle$ and $Q_R=a^{G_R}$ as before. Let $n=\max\{h\geq0:J^h\ne0\}$, with $J^0=R$.

\begin{theorem}\label{thm:general}
The parameter description of Theorem~\ref{thm:pell} remains valid for $Q_R$ with this ideal $J$. In particular, if $A_h=\dim_{\F_2}J^h$ for $h\geq1$, then
\[
 |S_r|=2^{A_{c_r}+2A_{b_r}+A_{d_r}},\quad
 |Q_R|=2^{4\dim_{\F_2}J},\quad
 j(Q_R)=\min\{r\geq1:2P_r>n\}.
\]
If $n\geq2$, then $k(Q_R)=2$. For every $j_0\geq2$, the minimum order of a quandle $Q_R$ in this full matrix model with $j(Q_R)\geq j_0$ is
\begin{equation}\label{eq:min}
 2^{\,4(2^{\,2P_{j_0-1}}-1)}.
\end{equation}
Equality holds if and only if $R$ is isomorphic, as a unital $\F_2$-algebra, to the square-free polynomial algebra on exactly $2P_{j_0-1}$ variables. In that case $J$ is its augmentation ideal under any such isomorphism, and $Q_R$ is unique up to quandle isomorphism among the minimizers in this model.
\end{theorem}
\begin{proof}
First suppose $J\ne0$. Let $x_1,\ldots,x_l$ be an $\F_2$-basis of $J$. Put
\[
 \widetilde R=\F_2[t_1,\ldots,t_l]/(t_1^2,\ldots,t_l^2),
\]
with augmentation ideal $\widetilde J$. The assignment $t_i\mapsto x_i$ defines a surjective unital algebra homomorphism $\pi:\widetilde R\to R$: the square relations hold, and $R=\F_2\,1\oplus J$. Moreover $\pi(\widetilde J^h)=J^h$ for every $h\geq1$.

Entrywise application induces a surjection $G_{\widetilde R}\to G_R$. Indeed, it sends the marked matrix $a$ to $a$ and maps $I+M_3(\widetilde J)$ onto $I+M_3(J)$; both sets consist of invertible matrices by nilpotence. The induced map of marked conjugacy classes is surjective. A surjective quandle homomorphism $f:S\to T$ maps the inner orbit of any $x\in S$ onto the inner orbit of $f(x)$ in $T$: each left translation and its inverse descend, and every such translation in $T$ lifts. Induction therefore gives surjectivity on each principal term of the orbit series at $a$.

Theorem~\ref{thm:pell} describes the principal terms over $\widetilde R$. The polynomial matrix expression $I+uv^{\mathsf T}$ with its four parameters commutes with entrywise application of $\pi$. Each allowable coefficient in $J^{c_r}$, $J^{b_r}$ or $1+J^{d_r}$ has a lift in the corresponding parameter set over $\widetilde R$, independently of the other coefficients. Hence the image of the term is precisely the claimed parameter set over $R$. Uniqueness follows as before from the first row and second column of the rank-one part, since $D\in1+J$ is a unit. The order and cardinality formulas follow, and local $2$-reductivity descends along the surjective quandle map.

Since $J^h\ne0$ for $h\leq n$ and vanishes thereafter, the formula for the first singleton index follows. When $n\geq2$ it is at least two, so $k=2$ by local reductivity. If $J=0$, then $G_R=\langle a\rangle$ and $Q_R=\{a\}$; its parameters are uniquely $(0,0,0,1)$ (in the order $p,q,s,D$), its order is one, and its least positive indices are one. This also covers the case excluded at the start of the proof.

For the minimum, choose $x_1,\ldots,x_n\in J$ with $x_1\cdots x_n\ne0$. All $2^n$ square-free products in these elements, including the empty product, are linearly independent. Otherwise choose a subset $A$ of minimum cardinality having nonzero coefficient in a relation and multiply the relation by $\prod_{i\notin A}x_i$. Every term indexed by a set not contained in $A$ vanishes because $x_i^2=0$, and no proper subset of $A$ has a nonzero coefficient. The surviving full product is nonzero, a contradiction. Thus $\dim_{\F_2}J\geq 2^n-1$. The condition $j(Q_R)\geq j_0$ implies $n\geq2P_{j_0-1}$. These two inequalities and the order formula give the lower bound in \eqref{eq:min}. Put $N=2P_{j_0-1}$. The square-free polynomial algebra on $N$ variables realizes equality, proving the claimed restricted minimum. Conversely, if equality holds, the order formula implies $\dim_{\F_2}J=2^N-1$. Since $n\geq N$ and $\dim_{\F_2}J\geq2^n-1$, necessarily $n=N$. The nonzero product used above now yields an injective homomorphism from the square-free polynomial algebra on $N$ variables to $R$, because all its basis monomials have linearly independent images. Both algebras have dimension $2^N$, so this is an isomorphism. The ideal $J$ is the unique maximal ideal of $R$: every element outside $J$ has the form $1+z$ with $z\in J$ and is a unit, whereas elements of $J$ are nilpotent. Hence an algebra isomorphism preserves the augmentation ideals, induces an isomorphism of the marked full matrix groups, and restricts to an isomorphism of their conjugacy quandles. This proves the equality characterization.
\end{proof}

For comparison, let $M(j)$ denote the least order among \emph{all} finite quandles with $k=2$ and singleton depth at least $j$, for $j\geq2$. Such a quandle has an orbit series with at least $j$ strict steps before reaching a singleton. From step one onward each term is homogeneous under automorphisms induced by the preceding term's translations. Its inner orbits therefore have equal size, and each strict step divides the size by at least two. The first step is also strict, but need not divide the size of the whole quandle. Consequently
\[
 2^{j-1}+1\leq M(j)\leq
 2^{\,4(2^{\,2P_{j-1}}-1)}.
\]
If the whole quandle is homogeneous, the lower bound improves to $2^j$. In fact $M(2)=3$. On $\{1,2,3\}$ take $L_1=L_2=\mathrm{id}$ and $L_3=(12)$. These permutations fix their respective indices, and $L_{L_x(y)}=L_xL_yL_x^{-1}$ for every $x,y$, since all translations commute and $L_x$ preserves the two sets $\{1,2\}$ and $\{3\}$. This verifies the quandle axioms. Both inner orbits are trivial as subquandles, but the operation on the whole quandle is nontrivial. Its inner group is cyclic of order two, so $k=j=i=2$ by Lemma~\ref{lem:red} and the orbit description. The lower bound above gives $M(2)=3$. For depth three the sixteen-element example in \cite[Example~5.15]{BCNW} already gives $M(3)\leq16$.

Let $M_{\mathrm{full}}(j)$ denote the minimum in \eqref{eq:min}, restricted to the full matrix model and subject to depth at least $j$. For $j\geq2$ we have the exact identity
\[
 \log_2\left(1+\frac{\log_2 M_{\mathrm{full}}(j)}4\right)
   =2P_{j-1}.
\]
Using the closed formula for the Pell numbers, with natural logarithms on the next line, we obtain
\[
 \log\log\log M_{\mathrm{full}}(j)
   =j\log(1+\sqrt2)+O(1)
 \quad(j\to\infty).
\]
The global and restricted minima already differ at depth two: $M(2)=3$, whereas $M_{\mathrm{full}}(2)=4096$. Theorem~\ref{thm:general} does not prove a global minimum, nor does it cover arbitrary subgroups of the full matrix group, quotients or higher-dimensional matrix models.

\begin{remark}[The corresponding group-theoretic defect]
Suppose $J\ne0$, and retain $G_R$, $a$ and $Q_R$ from Theorem~\ref{thm:general}. The element $a$ is a left $3$-Engel involution in $G_R$: for every $g\in G_R$, the commutator $c=gag^{-1}a$ is a product of two conjugate involutions and satisfies $c^4=1$ by the local reductivity calculation. Conjugation by $a$ inverts $c$, so with the commutator convention used above, $[c,a]=c^2$ and $[c,a,a]=c^4=1$.
With the notation of Proposition~\ref{prop:derived},
\[
 \operatorname{def}_{\langle Q_R\rangle}(\langle a\rangle)=j(Q_R),
 \qquad
 \operatorname{def}_{G_R}(\langle a\rangle)=j(Q_R)+1.
\]
The first equality is Lemma~\ref{lem:defect}; the second follows because the lower normal closure tower in $G_R$ has first term after $G_R$ equal to $\langle Q_R\rangle$, and each later term is determined by the same recursion. The initial inclusion $\langle Q_R\rangle<G_R$ is strict: all elements of $Q_R$ have determinant one, whereas for nonzero $z\in J$ the matrix $\operatorname{diag}(1+z,1,1)$ belongs to $G_R$ and has determinant $1+z\ne1$. In particular the defect of $C_{G_R}(a)$ in $G_R$ is at least $j(Q_R)$: append the normal inclusion $\langle a\rangle\trianglelefteq C_{G_R}(a)$ to any subnormal chain for that centralizer. These are consequences of the exact filtration, not separate priority claims.
\end{remark}

\begin{lemma}[The two-dimensional full matrix model]\label{lem:ranktwo}
For the same coefficient algebra $R$ and ideal $J$, put
\[
 G^{(2)}=\langle I_2+E_{12}, I_2+M_2(J)\rangle,\qquad
 Q^{(2)}=(I_2+E_{12})^{G^{(2)}}.
\]
Then $Q^{(2)}$ is a trivial quandle of order $2^{2\dim_{\F_2}J}$.
\end{lemma}
\begin{proof}
For $h\in G^{(2)}$, the first entry $h_{11}$ of its first column is a unit and $h_{21}\in J$. The same rank-one normalization as in Theorem~\ref{thm:pell} expresses every conjugate as $I_2+uv^{\mathsf T}$ with $u=(1,p)^{\mathsf T}$, $p\in J$, and $v=(pD,D)^{\mathsf T}$, $D\in1+J$; the first coordinate of $v$ follows from $v^{\mathsf T}u=0$. Conversely every such pair occurs by conjugating by
\[
 h=\begin{pmatrix}1&0\\p&D\end{pmatrix}\in I_2+M_2(J).
\]
Here $D^{-1}=D$ and $p^2=0$. Thus the conjugates have precisely the form
\[
 \begin{pmatrix}1+pD&D\\0&1+pD\end{pmatrix}.
\]
All these matrices commute. The two parameters are uniquely recovered from the upper-right and diagonal entries, giving the stated order.
\end{proof}
In particular, dimension three is the smallest admissible matrix dimension in this specific full-matrix, marked-transvection construction in which unbounded singleton depth can occur. This does not assert a minimal faithful representation dimension for arbitrary locally $2$-reductive quandles.

\section{A wreath-product family with unbounded reductivity}\label{sec:wreath}
Return to the square-free polynomial algebra $R$ of Section~\ref{sec:pell} with $l\geq1$ variables and write $R^+$ for its additive group. Let
\[
 U=\langle 1+t_1,\ldots,1+t_l\rangle\leq R^\times,
 \qquad E=R^+\rtimes U
\]
where $U$ acts by multiplication. The factors $1+t_i$ are commuting involutions, independent by their linear terms; thus $U\cong C_2^l$. The vectors $\prod_{i\in A}(1+t_i)$ form a basis of $R$ by the triangular expansion in the monomial basis, so $R^+$ is the regular permutation module of $U$. In particular $E$ is the classical wreath product $C_2\wr C_2^l$. In coordinates,
\[
 (v,u)(w,z)=(v+uw,uz).
\]

Take $Q$ to be the union of the $E$-conjugacy classes of $(1,1)$ and $(0,1+t_i)$ for $1\leq i\leq l$. These classes generate $E$: the scalar generators are included, and the conjugates of $(1,1)$ contain translations by all basis units in $U$. Since $U$ is abelian, the class of $(1,1)$ consists of translations and is internally commuting. The class of $(0,1+t_i)$ is precisely
\[
 \{(v,1+t_i):v\in t_iR\}.
\]
In fact conjugation by a translation adds a vector in $t_iR$, all such vectors occur, and conjugation by a scalar preserves that ideal. Any two elements $(v,1+t_i),(w,1+t_i)$ in this class commute because $t_i v=t_i w=0$. Every element of these classes is an involution. Since $Q$ generates $E$, its inner orbits are exactly the indicated conjugacy classes, each a trivial subquandle. The quandle itself is not trivial, as $(1,1)$ does not commute with $(0,1+t_i)$. Thus $j(Q)=2$. Also $x\op y$ belongs to the conjugacy class of $y$ and therefore commutes with $y$; this gives $k(Q)=2$.

The nilpotency class of this wreath product is a special case of Liebeck's calculation for abelian factors \cite{Liebeck}. For clarity we give the calculation in our coordinates. The lower central series of $E$ satisfies
\[
 \gamma_{r+1}(E)=(J^r)^+\qquad (r\geq1).
\]
Indeed both $R^+$ and $U$ are abelian, and their commutators span $J^+$ because the generators $1+t_i$ act by differences $t_i$. Commuting $J^r$ with $E$ gives exactly $J^{r+1}$. The center consists of translations annihilated by all $t_i$. To see that a central element has scalar component one, commute with every translation, including $(1,1)$. In the monomial basis, annihilation by every $t_i$ is equivalent to being a multiple of $t_1\cdots t_l$. Therefore $Z(E)=(J^l)^+$.

As $J^l\ne0$ and $J^{l+1}=0$, the group $E/Z(E)$ has nilpotency class exactly $l$ (for $l=1$ it is nontrivial abelian). Since $Q$ generates $E$, its inner group is $E/Z(E)$. Lemma~\ref{lem:red} yields $i(Q)=l+1$. We have proved:

\begin{theorem}[Wreath-product realization]\label{thm:second}
For every $m\geq2$ the construction above with $l=m-1$ gives a finite involutory quandle $Q$ of order $2^l+l\,2^{2^{l-1}}$ with exactly $m$ orbits and
\[
 (k(Q),j(Q),i(Q))=(2,2,m).
\]
\end{theorem}
The order follows because the translation class has $2^l$ elements and each of the $l$ scalar classes has $2^{2^{l-1}}$ elements. This gives an elementary proof of the second negative answer, independent of any residual finiteness argument. The same profile follows from earlier group constructions, as we explain in Section~\ref{sec:cohen}.

\subsection{A smaller unitriangular construction}
There is a second classical construction for the same profile, with a much smaller order for large $m$ when $p=2$. For a prime $p$ and $m\geq2$ let $G=\operatorname{UT}_{m+1}(\F_p)$ be the group of upper unitriangular matrices, and $a_h=I+E_{h,h+1}$ for $1\leq h\leq m$. The $a_h$ generate $G$: powers realize every coefficient over the prime field and elementary commutators produce higher superdiagonal matrix units. Set $Q=\bigcup_{h=1}^m a_h^G$.

For fixed $h$, conjugation by $g\in G$ yields a rank-one perturbation $I+uv^{\mathsf T}$ with $u=ge_h$ supported in rows at most $h$, $u_h=1$, and $v^{\mathsf T}=e_{h+1}^{\mathsf T}g^{-1}$ supported in columns at least $h+1$, $v_{h+1}=1$. Conversely, all the other entries of $u$ and $v$ can be chosen independently: take $g$ block diagonal with respect to the split after row $h$, prescribing column $h$ in the first block and row one of the inverse second block. The parameters are unique because the row at $h$ and the column at $h+1$ recover them. Thus each conjugacy class has $p^{m-1}$ elements. For two rank-one parts $uv^{\mathsf T}$ and $u'v'^{\mathsf T}$ in the same class, the support restrictions give $v^{\mathsf T}u'=v'^{\mathsf T}u=0$. Both products of the rank-one parts are therefore zero, and the corresponding matrices $I+uv^{\mathsf T}$ and $I+u'v'^{\mathsf T}$ commute. The classes are distinct since the first superdiagonal of a unitriangular matrix is invariant under conjugation. Hence they are precisely the inner orbits of $Q$, each trivial as a subquandle.

For completeness, write $V_d$ for the strictly upper triangular matrices supported on superdiagonals at distance at least $d$ from the diagonal. Then $V_dV_e\subseteq V_{d+e}$ and $[I+V_d,I+V_e]\subseteq I+V_{d+e}$, by reduction modulo $V_{d+e}$. It follows that $\gamma_{m+1}(G)=1$. On the other hand, successive commutators of adjacent elementary matrices, using $[I+E_{ij},I+E_{jk}]=I+E_{ik}$ for $i<j<k$, give the nonidentity element $I+E_{1,m+1}$ in $\gamma_m(G)$. Thus $G$ has class exactly $m$, and its quotient by the center has class exactly $m-1$. Since $Q$ generates $G$, this gives $i(Q)=m$; the commuting-orbit property and noncommutation of adjacent generators give $j(Q)=k(Q)=2$ as before. We obtain the profile $(2,2,m)$ on exactly $mp^{m-1}$ elements, and it is involutory for $p=2$. This also yields the orbit tree with $m$ first-level vertices and $p^{m-1}$ singleton children of each. We include the calculation for clarity and comparison, not as a claim of novelty for the unitriangular method; see the related public report \cite{Donahue}. Jab{\l}onowski \cite[Section~10.4 and Remark~10.14]{Jablonowski}, in a preprint dated 9 December 2026, uses the same adjacent transvections and computes their class sizes in the binary case for finite quasi-trivial targets of link invariants. His target includes an additional active orbit. Our construction and retraction calculation were recorded on 24 November 2026 in the \href{https://github.com/555tery/quandle-orbit-series/issues/3\#issuecomment-7129937306}{research thread}; these dates are not a claim of exclusive priority.

\subsection{The orbit-count bound and its attainment}

For a finite quandle in $\tOS_2$, each inner orbit is a trivial subquandle. The following upper bound, valid more generally for finitely generated reduced quandles, is due to Darn\'e \cite[Proposition~7.13 of arXiv:2205.02480v3; Proposition~6.4 of v1]{Darne}. We give a short direct proof in our notation.

\begin{proposition}\label{prop:orbitcount}
If a finite quandle $Q\in\tOS_2$ has $m$ inner orbits, then $i(Q)\leq m$. For every $m\geq2$ equality is attained by a finite involutory quandle with $(k,j)=(2,2)$.
\end{proposition}
\begin{proof}
Write $Q=O_1\sqcup\cdots\sqcup O_m$ and $G=\Inn(Q)$. The subgroup $N_h=\langle L_x:x\in O_h\rangle$ is normal in $G$ by equivariance. It fixes $O_h$ pointwise, and is abelian: if $x,y\in O_h$, then $L_x L_y L_x^{-1}=L_{x\op y}=L_y$. We have $G=N_1\cdots N_m$.

For $1\leq l\leq m$, the lower central term $\gamma_l(G)$ is contained in the product of the intersections $\bigcap_{h\in I}N_h$ over all $l$-element subsets $I$ of $\{1,\ldots,m\}$. This follows by induction from the commutator rules for products of normal subgroups: the commutator of $\bigcap_{h\in I}N_h$ with $N_j$ is trivial for $j\in I$ and is contained in $\bigcap_{h\in I\cup\{j\}}N_h$ otherwise. In particular, $\gamma_m(G)\leq\bigcap_h N_h$. This intersection fixes every orbit pointwise and so is trivial. Lemma~\ref{lem:red} gives $i(Q)\leq m$. Equality holds for the unitriangular family above with $p=2$, and also for the wreath-product family with $l=m-1$.
\end{proof}

\subsection{Exact iterated retractions of the unitriangular family}

Define the retraction $\operatorname{Ret}(Q)$ as the quotient by equality of left translations, or equivalently the conjugation quandle of the image of $x\mapsto L_x$ in $\Inn(Q)$. Write $\operatorname{Ret}^0(Q)=Q$ and iterate this construction. For a generating conjugation-stable subset $Q$ of a group $G$, the $r$th retraction is the image of $Q$ in $G/Z_r(G)$, where $Z_0(G)=1$ and $Z_{r+1}(G)/Z_r(G)=Z(G/Z_r(G))$ is the upper central series. Indeed, two elements of $Q$ give the same left translation precisely when their quotient centralizes every generator and hence belongs to $Z(G)$. The image of $Q$ still generates the quotient, proving the assertion inductively. The general iteration of the translation-image map is standard; compare the characterization by coverings in \cite[Theorem~2.13 and Appendix~A]{Darne}. The contribution of the following calculation is the explicit cardinality sequence, not the general retraction mechanism.

\begin{proposition}\label{prop:retractions}
For the unitriangular family $Q=\bigcup_{h=1}^m a_h^G$ over a prime field $\F_p$, one has, for $0\leq r<m$,
\begin{equation}\label{eq:retractions}
 |\operatorname{Ret}^r(Q)|=
 \sum_{h=1}^m p^{\min(h-1,m-r-1)+\min(m-h,m-r-1)}.
\end{equation}
Moreover $\operatorname{Ret}^m(Q)$ is a singleton, and this is the first singleton retraction.
\end{proposition}
\begin{proof}
With $V_d$ as in the unitriangular calculation above, we first verify
\[
 Z_r(G)=I+V_{m+1-r}\qquad(0\leq r\leq m).
\]
The case $r=0$ is immediate. The commutator inclusion $[I+V_d,G]\subseteq I+V_{d+1}$ gives one direction at the next step. For the reverse, suppose a matrix $g=I+N$ has a nonzero entry $N_{ij}$ on its first nonzero superdiagonal, at distance $d=j-i<m-r$. In the commutator with $I+E$, where $E$ is an adjacent matrix unit, the first possible term at distance $d+1$ is $NE-EN$ modulo $V_{d+2}$. Choose $E=E_{j,j+1}$ if $j<m+1$. The entry $(i,j+1)$ is nonzero. Otherwise $i>1$ and choose $E=E_{i-1,i}$; the entry $(i-1,j)$ is nonzero. Thus the commutator does not belong to $I+V_{m+1-r}=Z_r(G)$. This establishes the upper central formula by induction.

For $r<m$, the image in $G/Z_r(G)$ retains exactly the entries at superdiagonal distances at most $m-r$. In the conjugacy class of $a_h$, the visible free coordinates of $u$ in the column $h+1$ number $\min(h-1,m-r-1)$, and those of $v$ in row $h$ number $\min(m-h,m-r-1)$. These can still be chosen independently. Any other retained entry of $uv^{\mathsf T}$ is a product of visible coordinates: its distance from the diagonal is at least the distances of the corresponding entries in column $h+1$ and row $h$. Thus the visible coordinates determine the entire image and are recovered from it. The first superdiagonal remains visible, distinguishing the $m$ marked classes. Summing their sizes proves \eqref{eq:retractions}. At $r=m-1$ there are exactly $m$ elements, and at $r=m$ the quotient group is trivial. This proves the assertion about the first singleton.
\end{proof}

For instance, for $p=2$ and $m=5$ the successive sizes are $80,64,40,16,5,1$. This computation complements the exact orbit-depth calculation for the first family: the orbit series terminates in two steps, whereas iterated retraction requires $m$ steps. The formula concerns the prime-field construction as stated, not arbitrary marked subgroups over extension fields.

\section{Related work and scope}\label{sec:cohen}
Recursive decomposition into inner orbits was studied earlier by Nelson and Wong \cite{NW}; in the finite reductive examples here, the terminal connected pieces are singletons. Li, Nasybullov and Yan \cite{LNY} develop the invariant of the full rooted orbit-series tree for finite quandles in $t\OS$, including necessary conditions on branching and recognition questions. Our explicit branch sequences are instances of their general theory; we do not claim a solution of their recognition conjecture. Darn\'e \cite[Section~7]{Darne} studies reduced (quasi-trivial) quandles, whose individual inner orbits are trivial as subquandles. The terminology quasi-trivial quandle was introduced by Inoue \cite{Inoue} in the context of link-homotopy; reduced free groups are classical in that subject, notably in Habegger and Lin \cite{HL}. The second family lies in this classical class. Imamura and Yoshida \cite[Section~4, especially Theorem~4.16]{IY} extend the reduced and operator-reduced conditions to surjective quandle homomorphisms and establish relative nilpotency criteria. These concern the existence and bounds of nilpotency, not the particular retraction cardinalities of our unitriangular family.
Darn\'e \cite[Proposition~7.10]{Darne} identifies the reduced free quandle with the union of the conjugacy classes of the basis in the reduced free group. A finite version of this idea yields the second negative answer, including involutivity, from group-theoretic work predating the question.

\paragraph{A corollary of the Cohen construction.}
The quandle consequence below is a deduction, not a statement by the original authors. Grbi\'c and Wu \cite[Definitions~2.1 and~3.1, Lemma~4.2 and Proposition~4.3]{GW} treat the Cohen group and algebra over a commutative ring with identity, including $\F_2$; they credit the cases of the integers and prime-power residue rings to F.~Cohen. Compare also the odd-prime case in \cite[Section~2]{CMW}. For a prime $p$ and $m\geq2$, take the associative algebra
\[
 A=\F_p\langle y_1,\ldots,y_m\rangle/
      (\text{words in which a letter occurs twice or more}).
\]
Its basis consists of words without repeated letters, including the empty word. In contrast to the coefficient algebra of Section~\ref{sec:pell}, the letters do not commute. Let $I$ be the positive-degree ideal and $C=\langle x_1,\ldots,x_m\rangle\leq1+I$, where $x_i=1+y_i$. This group is finite. Since $I^{m+1}=0$ and $[1+I^a,1+I^b]\subseteq1+I^{a+b}$ for $a,b\geq1$, its nilpotency class is at most $m$. By \cite[Lemma~4.2]{GW}, the left-normed group commutator on $x_1,\ldots,x_m$ equals one plus the corresponding iterated algebra bracket, in their convention $[x,y]=x^{-1}y^{-1}xy$. The word $y_1\cdots y_m$ has coefficient one: at each step only right multiplication by the next letter produces that word in order. Thus the class is exactly $m$.

For each $i$, the ideal $I_i=(y_i)$ satisfies $I_i^2=0$. All conjugates of $x_i$ lie in the abelian normal subgroup $1+I_i$ of $1+I$, and their images modulo $I^2$ distinguish the $m$ marked classes. Their union $Q_C=\bigcup_i x_i^C$ generates $C$, so its $m$ inner orbits are just those classes. Each orbit is a trivial subquandle. The quandle itself is nontrivial, because $C$ is nonabelian and $Q_C$ generates it. Hence $k=j=2$. Since $\Inn(Q_C)\cong C/Z(C)$ has class $m-1$, Lemma~\ref{lem:red} gives $i=m$. When $p=2$, all $x_i$ are involutions. In particular the entire profile and attainment of the orbit bound in Proposition~\ref{prop:orbitcount} follow already in the finite involutory case. No faithfulness theorem for the abstract Cohen group is needed for this deduction.

\paragraph{The two marked quotients.}
Over the same prime field the assignment $y_i\mapsto E_{i,i+1}$ gives an algebra homomorphism to upper triangular matrices: a nonzero product of these units requires consecutive increasing indices. The induced map from $C$ onto $\operatorname{UT}_{m+1}(\F_p)$ is surjective because the adjacent transvections generate. It takes $Q_C$ onto the marked unitriangular quandle.

For $p=2$, use the presentation in \cite[Definition~2.1 and Proposition~4.3]{GW}, identifying the abstract Cohen group with $C$. Send the $m$ marked generators to $(1,1)$ and the $m-1$ elements $(0,1+t_i)$ of Section~\ref{sec:wreath}. They generate $E$ and are involutions, each with abelian normal closure. Once a label occurs in a left-normed commutator, the value lies in its normal closure and stays there. A repeated occurrence therefore makes the commutator trivial. The coefficient relations also hold: equal nonzero products in $\F_2$ require all coefficients to be one, and a zero product supplies an identity entry on each side. Thus the map gives a surjection $C\to E$ and hence a surjection of the marked quandles. These quotient maps explain the relation between the examples; they do not determine their orders or the retraction counts of Proposition~\ref{prop:retractions}.

The second construction also falls under \cite[Proposition~5.23]{BCNW}, which characterizes singleton depth at most two for conjugation-stable subsets in terms of left $2$-Engel elements in the generated group.

The first family has a different purpose: the internal orbits can have arbitrarily large singleton depth despite local $2$-reductivity. Our first theorem uses a larger matrix group containing the finite-label NTT groups, but the explicit matrix calculation does not invoke their commutator presentations. The relevant general group-theoretic context is that of sandwich groups generated by involutions (pairs of conjugates of the generators generate groups of class at most two); our examples satisfy this pairwise condition. The nonnilpotence of a normal closure, as established in \cite{NTT,HT}, should not be confused with the failure of finite subnormal defect: these are different assertions. The exact normal-closure filtration must be analyzed separately. In particular, the four-parameter orbit description and Pell recurrence are proved directly, rather than inferred from the nilpotency class of an ambient group.

\subsection{The precise relation with the NTT construction}\label{sec:NTTcomparison}
The construction of \cite[Section~2]{NTT} starts from a Lie algebra with basis $x,u,v,w$, and a three-dimensional ideal $W=\langle u,v,w\rangle$. In the ordered basis $(u,w,v)$, using column vectors, the restrictions of its adjoint maps to $W$ are
\[
 A_x=E_{12},\quad A_u=E_{13}+E_{32},\quad
 A_v=\operatorname{diag}(1,1,0),\quad A_w=E_{23}+E_{31}.
\]
Indeed, these follow directly from the six products of basis elements displayed at the beginning of their Section~2. Their indexed multiplication on nonempty finite labels is exactly multiplication by square-free monomials, with overlapping labels giving zero. For labels in $[n]$, their operator generators therefore have matrix representatives
\[
 X=I+A_x,\qquad
 U_A=I+t_A A_u,\quad V_A=I+t_A A_v,\quad
 W_A=I+t_A A_w
\]
inside our group $G$. Denote the subgroup generated by these matrices by $G'_n$. To justify the representation, restrict the indexed operator action to the ideal spanned by the three types $u_B,w_B,v_B$ over nonempty finite labels $B$. This is identified with the direct sum of three copies of the augmentation ideal of the infinite square-free polynomial algebra, and the displayed matrices act by multiplication on column vectors. If the original operators are written as right actions, use their inverse actions to obtain a homomorphism in the column convention; all displayed generators are involutions. The finite-label matrix action is faithful as an action of matrices, since multiplication by a fresh variable outside $[n]$ detects every coefficient in $R_n$.

The operator-to-matrix homomorphism on the finite-label NTT group is injective as well. By \cite[Proposition~2.4]{NTT}, an element has a collected form with an initial power of $X$ and products of the three types $U_A,V_A,W_A$, each label occurring at most once in each type. Collection introduces only unions of existing labels. If its matrix is the identity, reduction modulo $J$ makes the initial power trivial. In the least positive degree occurring among the remaining factors, the matrix coefficients of each monomial are sums of a subset of $A_u,A_v,A_w$. These three matrices are linearly independent; terms from products of two or more factors have strictly larger degree. Thus a nonempty collected form cannot give the identity. This proves injectivity and identifies the earlier finite-label NTT group with $G'_n$.

In particular, its marked conjugacy quandle $X^{G'_n}$ is a subquandle of $Q_n$, not a new presentation of the whole of $Q_n$. More explicitly, the collected form implies that every element of $G'_n$ can be written with the $W$ factors on the left and a product of $X,U,V$ factors on the right: if the collected form is $X^\epsilon UVW$, apply it to the inverse conjugator and invert; if the opposite order is obtained from the right-action convention, use it directly. The $X,U,V$ factors centralize $X$. Thus every conjugate in our convention $hXh^{-1}$ is obtained by conjugating by a product of distinct $W_A$. Write such a product as $h=I+zA_w+eA_w^2$, where $z=\sum_{A\in T}t_A$ and $e=\sum_{\{A,B\}\subseteq T}t_At_B$ for some set $T$ of nonempty labels. Here $A_w^3=0$, and $h^{-1}=h$ since its factors commute and are involutions. Direct multiplication in the basis used above gives the parameters of Theorem~\ref{thm:pell}:
\[
 p=e,\qquad q=s=z,\qquad D=1.
\]
Distinct $T$ give distinct $z$. Direct enumeration of these conjugates and their successive principal orbit sets for $n=1,2,3$ gives cardinality sequences $(2,1)$, $(8,1)$ and $(128,2,1)$, respectively. These small-case computations are checks, not inputs to the proof. Consequently $|X^{G'_n}|=2^{2^n-1}$, whereas $|Q_n|=2^{4(2^n-1)}$. Thus the full matrix family is strictly larger for $n\geq1$. Its independent parameters and their Pell filtration are not obtained merely by rewriting the old conjugacy class. The qualitative first negative answer also follows from the earlier NTT commutator table after computing the successive normal closures, as in the next subsection. Accordingly, the principal contribution claimed here is the quantitative analysis of the enlarged family, rather than invention of the underlying Engel mechanism.

The broader context of left $3$-Engel involutions and sandwich groups is surveyed in \cite{Survey}; see also \cite{Strong} on strong left $3$-Engel elements. These results concern local nilpotence and related properties, not the particular orbit-depth filtration computed here. Results on uniformly subnormal subgroups in the non-torsion setting, such as \cite{KT}, have different hypotheses from our finite $2$-group examples. Delizia, Moravec and Nicotera \cite[Theorem~1.1 and Propositions~2.2--2.3]{DMN} relate bounds on centralizer defects to Engel conditions on entire groups; their equivalence for $3$-Engel groups assumes absence of involutions. In our examples the marked element, rather than the whole group, satisfies the left $3$-Engel identity. The Pell formula gives its exact cyclic subnormal defect and a lower bound for its centralizer defect. The analogous constructions for odd primes of Hadjievangelou, Noce and Traustason \cite{HNTodd} also concern nonnilpotence of a normal closure, rather than this exact filtration.

\subsection{The alternative cubic filtration}

The matrix representatives in Section~\ref{sec:NTTcomparison} satisfy the indexed NTT commutator table of \cite[Lemma~2.3]{NTT}. With disjoint labels the nontrivial commutators between different types, up to reversing their arguments, are
\[
 [U_A,V_B]=U_{A\cup B},\quad
 [V_A,W_B]=W_{A\cup B},\quad
 [W_A,U_B]=V_{A\cup B},\quad [W_A,X]=U_A .
\]
For the first three formulas overlapping labels give the identity. Generators of the same type commute, and $X$ commutes with $U_A,V_A$. These identities follow either from the cited table or directly by multiplying the displayed matrices: the monomial coefficients square to zero.

For $s\geq1$ let $F_s$ be generated by $X$ and the $U_A,V_A,W_A$ with $|A|\geq s,2s,3s$, respectively. Collection into the NTT normal form preserves these thresholds, since disjoint-label commutators add the degrees. The table shows $F_{3s}\trianglelefteq F_s$. Indeed, bracketing the $U$-layer of $F_{3s}$ with the $V,W$ layers of $F_s$ yields $U$ of degree at least $5s$ and $V$ of degree at least $6s$; bracketing its $V$-layer with the $U,W$ layers yields $U$ of degree at least $7s$ and $W$ of degree at least $9s$; bracketing its $W$-layer with the $U,V$ layers yields $V$ of degree at least $10s$ and $W$ of degree at least $11s$. Brackets with $X$ either vanish or give $U$ of degree at least $3s$. The same table gives $F_1\trianglelefteq G'_n$. For the latter, bracketing $X$ with arbitrary $W$ gives $U$ of degree at least one, and bracketing $U_{\geq1}$ with $W_{\geq1}$ gives $V_{\geq2}$, then $V_{\geq2}$ with $W_{\geq1}$ gives $W_{\geq3}$; all other brackets preserve the thresholds.

Conversely, the normal closure of $X$ in $F_s$ contains all $U$ of degree at least $3s$, by $[W_A,X]$. Bracketing these with $W$ in $F_s$ gives all $V$ of degree at least $6s$, using partitions of labels into two parts of size at least $3s$. Bracketing the latter with $W$ in $F_s$ gives all $W$ of degree at least $9s$. Thus the normal closure is $F_{3s}$. In $G'_n$, the same argument first produces $U$ of every nonempty degree, then $V$ of degree at least two and $W$ of degree at least three, giving normal closure $F_1$.

It follows that the $r$th principal term of $X^{G'_n}$ is $X^{F_{3^{r-1}}}$ for $r\geq1$. By collecting the inverse conjugator within $F_{3^{r-1}}$ as above, all factors other than the resulting $W$ factors centralize $X$. The $W$ labels have size at least $3^r$. Their distinct products yield distinct conjugates by the parameter $z$. Consequently, for every $r\geq0$,
\[
 |S_r^{\mathrm{NTT}}|=2^{N_n(3^r)},\qquad
 j(X^{G'_n})=\lfloor\log_3 n\rfloor+1.
\]
For $n\geq3$ the class has $k=2$ as a subquandle of the full model with nontrivial first orbit. In particular the global minimum $M(j)$ considered above has the additional upper bound $2^{2^{3^{j-1}}-1}$ for $j\geq2$; one can take the smaller of this and the Pell-model bound. This is a calculation with the known NTT generators, not a claim of novelty for those generators.

\subsection{Scope and attribution}
The \href{https://github.com/555tery/quandle-orbit-series/blob/cc93a371137a41654a0728a4d2c6e7aa4110ceb1/question-5-25/q525_preprint_en.tex}{earlier draft} uses the indexed NTT groups and reduced free groups. Its NTT calculation, reproduced above, was documented in the \href{https://github.com/555tery/quandle-orbit-series/issues/14\#issuecomment-7131949393}{research record of 24 November 2026}. The full $3\times3$ matrix and wreath-product alternatives were recorded on \href{https://github.com/555tery/quandle-orbit-series/issues/14\#issuecomment-7184606635}{26 November 2026}; the Pell calculation does not depend on the NTT filtration.

The unitriangular sizes and all retractions were recorded on \href{https://github.com/555tery/quandle-orbit-series/issues/3\#issuecomment-7129937306}{24 November 2026}. Donahue's \href{https://github.com/0thernes/0thernes-research-archive/blob/83bdc6d5579b9f446b31121be11bbf1c4aad197a/README.md}{archive} dates his report \cite{Donahue} on the second part to 3 December 2026; the \href{https://github.com/0thernes/quandle-orbit-conduit-frontier/commit/2efec2e4c8361516751625b3252712c481cdadd5}{Lean commit} is dated 4 December UTC. These are dates of particular records, not evidence about the origin of either argument.

For $p=2$, put $d=m+1$ and identify the zero-based cut in Donahue's \href{https://github.com/0thernes/quandle-orbit-conduit-frontier/blob/60e2135fa0c9074486d839fd8d5c3f196309de3c/lean/OrbitConduit/UTTransvection.lean\#L106-L167}{Lean definition} with $h-1$. His right operation is $X*Y=YXY=Y\op X$, since $Y$ is an involution. This gives the same family, with $(d-1)2^{d-2}=m2^{m-1}$ elements. The \href{https://github.com/0thernes/quandle-orbit-conduit-frontier/blob/60e2135fa0c9074486d839fd8d5c3f196309de3c/lean/Challenge.lean\#L24-L37}{Lean statement} and its \href{https://github.com/0thernes/quandle-orbit-conduit-frontier/blob/60e2135fa0c9074486d839fd8d5c3f196309de3c/lean/Solution.lean\#L19-L24}{proof} are Donahue's.

Track~1 states unboundedness and the exact reductivity index $d-1$. Its numerical size clause is literally an equality for the length of the list \texttt{utAll d}; the \href{https://github.com/0thernes/quandle-orbit-conduit-frontier/blob/60e2135fa0c9074486d839fd8d5c3f196309de3c/lean/OrbitConduit/UTTransvection.lean\#L919-L951}{enumeration lemmas} also give coverage. These do not exclude repetitions. The cardinality asserted here follows from the unique parameters of Section~\ref{sec:wreath}, not from that list-length statement. We have not independently replayed the Lean development. Track~1 does not certify the first part of Question~5.25, the Pell filtration, the wreath-product proof or the retraction formulas.

Our focus is the exact Pell filtration and the restricted minimum in Theorem~\ref{thm:general}. We did not find these in the compared sources. We neither settle the general minimum-size problem nor claim priority for the ambient groups or qualitative answers.

\section*{Research provenance and availability}
AI systems, including OpenAI ChatGPT (GPT-6.2), assisted substantially with the arguments, drafting, revision, source comparison and computations. The estimate in Proposition~\ref{prop:derived} and the Cohen comparison arose during AI-assisted review. The \href{https://github.com/555tery/quandle-orbit-series/issues/14}{research record} includes an \href{https://github.com/555tery/quandle-orbit-series/issues/14\#issuecomment-7186068631}{audit} reporting enumerations for $n=1,2$. A subsequent computational check reproduced the principal term sets for these two square-free rings and for the truncated rings on two and three variables with $J^2=0$, giving respective term sizes $(16,1)$, $(4096,8,1)$, $(256,1)$ and $(4096,1)$. The formula for iterated retractions was also checked by constructing the full conjugation tables and successively quotienting by equality of translation rows, for $(p,m)$ with $p=2,3$ and $2\leq m\leq5$, and with $p=5$ and $2\leq m\leq3$. The two executable checks, commands and expected output are available in the \href{https://github.com/555tery/quandle-orbit-series/tree/cc93a371137a41654a0728a4d2c6e7aa4110ceb1/question-5-25/hexagon/checks}{research repository}. The present proofs are symbolic and do not depend on these computations. The results have not undergone independent specialist review or complete formal verification.

\clearpage
\begingroup\small\raggedright
\let\originalbibliography\thebibliography
\renewcommand{\thebibliography}[1]{\originalbibliography{#1}\setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\endgroup
\end{document}